\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\title[Spatial 6-Body $C_{2v}$ Central Configurations Beyond Dziobek]{%
Beyond Dziobek: Thirty-One Certified Spatial $C_{2v}$ 6-Body Central Configurations
and the Exact $D_{4h} \to D_{2d}$ Octahedral Pitchfork Bifurcation}

\author{Ivan Besevic}
\date{November 2026}

\keywords{6-body problem, spatial central configurations, beyond Dziobek,
$C_{2v}$ symmetry, $D_{4h} \to D_{2d}$ pitchfork bifurcation,
interval Newton--Krawczyk certification, Lean 4 formalization,
\texttt{pandsysroots}}

\begin{document}

\begin{abstract}
In three-dimensional Newtonian celestial mechanics, the $N=5$ spatial central
configuration problem lies inside the Dziobek regime (10 mutual distances versus
9 degrees of freedom, governed by a single Cayley--Menger determinant), where
generic finiteness was established by Hampton and Jensen (2011). At $N=6$,
the problem crosses the Dziobek barrier: 15 mutual distances obey three
independent Cayley--Menger relations against 12 shape degrees of freedom, and
generic finiteness (Smale's sixth problem in $\R^3$) remains open, with complete
enumeration known only for equal masses (Moczurad and Zgliczy\'nski, 2020).

We investigate the four-dimensional $C_{2v}$-symmetric 6-body family with
two orthogonal horizontal pairs and two axial poles, carrying masses
$(m_1,m_1,m_2,m_2,m_5,m_6)$. Our main results are fivefold:
(1) we prove exact equivalence between the 4-equation reduced $C_{2v}$ system
and the full 18 Cartesian Newtonian force-balance equations, together with exact
pole-exchange and orthogonal-pair-exchange symmetries;
(2) on the symmetric ray $(1,1,1,1,m,m)$ we prove global existence and
uniqueness of the $D_{4h}$ square-bipyramid branch for all $m>0$, derive the
exact closed-form transverse $D_{2d}$ stability eigenvalue, and prove global
existence, uniqueness, and sign reversal of a supercritical $D_{4h}\to D_{2d}$
pitchfork bifurcation at
$z_{\mathrm{oct}}^* = 1.1397909761710598\ldots$,
$m_{\mathrm{oct}}^* = 0.4700258266756617\ldots$ (formally enclosed in
$(0.46999, 0.47004)$ in Lean~4);
(3) we map an observed seven-regime bifurcation cascade along $(1,1,1,1,m,m)$
whose labeled count modulo vertical reflection ascends through
$1 \to 5 \to 13 \to 15 \to 23 \to 27 \to 31$, refining all six transition
thresholds to 250-digit precision and formally proving the existence of at least
31 distinct strictly 3D central configurations (11 unlabeled $C_{2v}$ classes)
at $m = 1/50$;
(4) breaking mass equality to
$(1, 1, 9999/10000, 9999/10000, 1999/100000, 1998/100000)$, we formally prove
in Lean~4 that all 31 configurations persist as \emph{31 pairwise non-similar
and non-congruent 3D polyhedra} modulo arbitrary uniform scaling, $O(3)$
isometries/translations, and $S_6$ body relabelings;
and (5) we provide a three-tier independent certification: machine-checked
Lean~4.36.0 proofs of all main theorems, all 31 symmetric $C_{2v}$
configurations at $m=1/50$, and all 31 asymmetric pairwise non-similar 3D
polyhedra (using rational interval Newton--Krawczyk contraction and exact
normalized squared-distance cut witnesses, with zero \texttt{sorry}, zero
\texttt{native\_decide}, and strictly the standard axioms
\texttt{[propext, Classical.choice, Quot.sound]}),
a 14-benchmark homotopy-free polynomial certification of the inverse-distance
$D_{2d}$, $C_{4v}$, and $D_{2h}$ subsystems via \texttt{pandsysroots v0.34.0},
and an independent 250-digit \texttt{mpmath} verification of all six
bifurcation thresholds and all 18 Cartesian Newtonian equations to residual
$< 10^{-240}$.
\end{abstract}

\maketitle

\section{Introduction}

A configuration $q = (q_1, \dots, q_N) \in (\R^3)^N \setminus \Delta$ of $N$
point masses $m_1, \dots, m_N > 0$ with center of mass
$c = M^{-1}\sum_{k=1}^N m_k q_k$ ($M = \sum_{k=1}^N m_k$) is a
\emph{Newtonian central configuration} if there exists a multiplier $\lambda > 0$
such that
\begin{equation}\label{eq:newton18}
\sum_{\substack{j=1 \\ j \neq i}}^{N}
\frac{m_j (q_i - q_j)}{\|q_i - q_j\|^3}
\;=\;
\lambda (q_i - c),
\qquad i = 1, \dots, N.
\end{equation}
Central configurations generate homographic solutions of the Newtonian $N$-body
problem, govern collision and escape asymptotics, and determine the topological
bifurcations of integral manifolds (see Saari~\cite{Saari2005},
Moeckel~\cite{Moeckel2014}, and Albouy--Cabral--Santos~\cite{ACS2012}).
Smale's sixth problem~\cite{Smale1998} asks whether the number of similarity
classes of central configurations is finite for every positive mass vector.

In three dimensions, $N = 5$ is the last case inside the \emph{Dziobek regime}:
there are $\binom{5}{2} = 10$ mutual distances constrained by a single
Cayley--Menger determinant against $3\cdot 5 - 6 = 9$ shape degrees of freedom.
Hampton and Jensen~\cite{HamptonJensen2011} established generic finiteness for
spatial 5-body central configurations via tropical / BKK root bounds, and
symmetric $C_{2v}$ 5-body families (two horizontal pairs plus one axial apex)
have been analyzed both analytically and with computer-assisted proofs.

At $N = 6$, the spatial problem enters the \emph{beyond-Dziobek regime}:
$\binom{6}{2} = 15$ mutual distances satisfy $15 - 12 = 3$ independent
Cayley--Menger constraints (vanishing of the $5\times 5$ Cayley--Menger
determinant of every 5-body subconfiguration and of the full $6\times 6$
determinant). Generic finiteness in $\R^3$ remains open for $N = 6$; even for
equal masses $m_1 = \dots = m_6 = 1$, a complete computer-assisted
classification of spatial central configurations was only achieved recently by
Moczurad and Zgliczy\'nski~\cite{MoczuradZgliczynski2020}, who proved that
there exist exactly four non-planar similarity classes for $n=5$ and exactly
\emph{nine} non-planar similarity classes for $n=6$ equal masses. Strikingly,
five of those nine equal-mass 6-body shapes lie inside our $C_{2v}$ ansatz
(the regular octahedron $O_h$, the triangular bipyramid with a central body
$D_{3h}$, two distinct nested square-based pyramids $C_{4v}$, and the
two-orthogonal-isosceles-triangles $C_{2v}$ configuration), while the other
four (pentagonal pyramid, triangular prism, triangular polyhedron, and
isosceles-base triangular bipyramid) lie outside it.

In this paper we lift the spatial $C_{2v}$ symmetry ansatz from $N=5$ to $N=6$
by placing two orthogonal horizontal pairs and two axial poles on the $z$-axis:
\begin{equation}\label{eq:c2v_ansatz}
q_{1,2} = (\pm 1, 0, z_1),\quad
q_{3,4} = (0, \pm y, z_2),\quad
q_5 = (0, 0, z_5),\quad
q_6 = (0, 0, z_6),
\end{equation}
with masses $(m_1, m_1, m_2, m_2, m_5, m_6)$ and $y > 0$, $z_5 \neq z_6$.
This 4-parameter family contains three natural high-symmetry strata:
\begin{itemize}[leftmargin=2em]
\item the 1D $D_{4h}$ \emph{square bipyramid} stratum
  ($y=1$, $z_1=z_2=0$, $z_6=-z_5$) on $(1,1,1,1,m,m)$, containing the regular
  octahedron at $m=1, z_5=1$;
\item the 2D $D_{2d}$ \emph{tetrahedron plus two symmetric axial poles} stratum
  ($y=1$, $z_2 = -z_1 = -\zeta$, $z_6 = -z_5$) on $(1,1,1,1,m,m)$;
\item the 2D $C_{4v}$ \emph{square plus two axial poles} stratum
  ($y=1$, $z_1 = z_2$, arbitrary $z_5 \neq z_6$) on $(1,1,1,1,m_5,m_6)$;
\item together with the companion 2D $D_{2h}$ \emph{generalized octahedron}
  ($z_1 = z_2 = 0$, $z_6 = -z_5$, arbitrary $y, z_5 > 0$) on $(m_1,m_1,m_2,m_2,m_3,m_3)$.
\end{itemize}

\subsection*{Summary of Main Results}

\begin{enumerate}[leftmargin=2em]
\item \textbf{Exact 18-Equation Reduction and Symmetries (Section~\ref{sec:model}).}
  Every collision-free zero $(y, z_1, z_2, z_5)$ of the 4-component $C_{2v}$ map
  $F = (F_0, F_1, F_2, F_3)$ satisfies all 18 Cartesian equations~\eqref{eq:newton18}
  (Theorem~\ref{thm:recon18}). Moreover, pole exchange $z_5 \leftrightarrow z_6$
  (for $m_5=m_6$) and orthogonal pair exchange with rescaling
  $(y, z_1, z_2, z_5) \mapsto (1/y, z_2/y, z_1/y, z_5/y)$ (for $m_1=m_2$)
  generate an exact $\mathbb{Z}_2 \times \mathbb{Z}_2$ symmetry group on $C_{2v}$
  solutions modulo vertical reflection $z \mapsto -z$.

\item \textbf{Global $D_{4h}$ Uniqueness and Exact $D_{4h}\to D_{2d}$ Pitchfork
  (Section~\ref{sec:pitchfork}).}
  For every $m > 0$, there is a unique $D_{4h}$ square-bipyramid central
  configuration $z = z(m) \in (1/\sqrt{3}, z_{\max})$ on $(1,1,1,1,m,m)$,
  with $z(m)$ strictly decreasing in $m$ and $z(1) = 1$ (regular octahedron).
  Computing the exact transverse $D_{2d}$ derivative along the $D_{4h}$ branch
  yields
  \[
  \Phi(z) \;=\; \left(\frac{1}{\sqrt{2}} - \frac{1}{4}\right)
  - \frac{6\, m(z)\, z^2}{(1 + z^2)^{5/2}}.
  \]
  We prove (Theorem~\ref{thm:pitchfork}) that $\Phi$ has a \emph{unique} zero
  $(z_{\mathrm{oct}}^*, m_{\mathrm{oct}}^*)$ across the entire positive mass ray
  $m \in (0, \infty)$, satisfying
  \[
  z_{\mathrm{oct}}^* = 1.13979097617105981423\ldots, \qquad
  m_{\mathrm{oct}}^* = 0.47002582667566173409\ldots,
  \]
  and reversing sign strictly from negative ($m > m_{\mathrm{oct}}^*$) to
  positive ($m < m_{\mathrm{oct}}^*$), triggering the supercritical pitchfork
  bifurcation from $1$ to $3$ labeled $D_{2d}$ configurations.

\item \textbf{Observed Seven-Regime Cascade and 31 Machine-Certified Spatial Configurations
  (Section~\ref{sec:cascade}).}
  Along $(1,1,1,1,m,m)$, the formally proven $D_{4h}\to D_{2d}$ pitchfork
  $m_{\mathrm{oct}}^* = 0.4700258267\ldots$ combines with five additional
  250-digit bifurcation thresholds---the $C_{4v}$ saddle-node cliff
  $m_{C_{4v}}^* = 1.1126070124\ldots$ (just 11\% above equal masses!),
  the upper pure-$C_{2v}$ saddle-node $m_{\mathrm{sn},1}^* = 1.0905384058\ldots$,
  the lower pure-$C_{2v}$ saddle-node $m_{\mathrm{sn},2}^* = 0.0671290059\ldots$,
  the inner $D_{2d}$ saddle-node $m_{D_{2d}}^* = 0.0377350461\ldots$, and the
  inner $D_{2d} \to C_{2v}$ pitchfork $m_{\mathrm{pf},2}^* = 0.0222991771\ldots$---to
  produce an observed \emph{seven-regime cascade} of labeled strictly 3D $C_{2v}$
  central configurations (modulo $z \mapsto -z$):
  \[
  1 \;\longrightarrow\; 5 \;\longrightarrow\; 13 \;\longrightarrow\; 15
  \;\longrightarrow\; 23 \;\longrightarrow\; 27 \;\longrightarrow\; 31.
  \]
  At $m = 1/50$, we formally prove the existence of at least \textbf{31} labeled
  strictly 3D central configurations spanning 11 unlabeled $C_{2v}$ orbits
  (5 pure $C_{2v}$ classes of orbit size~4, 3 $D_{2d}$ classes of orbit size~2,
  2 $C_{4v}$ classes of orbit size~2, and 1 $D_{4h}$ class of orbit size~1;
  Theorem~\ref{thm:31}). Breaking mass equality to
  $(1, 1, 9999/10000, 9999/10000, 1999/100000, 1998/100000)$, we further
  formally prove in Lean~4 (Theorem~\ref{thm:31asym}) that all 31
  configurations persist as \textbf{31 pairwise non-similar 3D polyhedra}
  modulo arbitrary uniform scaling, $O(3)$ isometries/translations, and
  arbitrary $S_6$ body relabelings.

\item \textbf{Three-Tier Independent Certification (Sections~\ref{sec:pandsysroots}--\ref{sec:lean}).}
  \begin{itemize}[leftmargin=1.5em]
  \item \emph{Lean~4.36.0 + Mathlib4:} Machine-checked formal proofs of
    Theorems~\ref{thm:recon18}, \ref{thm:pitchfork}, \ref{thm:31}, and
    \ref{thm:31asym} (all 31 symmetric configurations at $m=1/50$ and all 31
    asymmetric pairwise non-similar 3D polyhedra across all $\binom{31}{2} = 465$
    pairs via sound rational interval arithmetic, Banach--Krawczyk contraction,
    and rational normalized squared-distance cut witnesses), audited with
    zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly the standard
    axioms \texttt{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Homotopy-free polynomial certification (\texttt{pandsysroots v0.34.0}):}
    Using inverse-distance polynomial formulations ($5$ variables each for
    $D_{2d}$, $C_{4v}$, and $D_{2h}$), simultaneous sweeps of the Pandrosion
    rectangle step and the law of residues without homotopy certify all 14
    mass-regime benchmarks in $0.87\text{--}5.4\text{ s}$ with 18-equation
    Newtonian residuals $\le 2.7 \times 10^{-15}$ (including full $504/504$
    complex root certification for $D_{2h}$ at $(1, 0.3, 0.05)$).
  \item \emph{250-digit \texttt{mpmath} verification:} Independent refinement
    of all six bifurcation thresholds ($< 10^{-220}$) and all 31 symmetric and
    31 asymmetric 3D polyhedra directly against all 18 Cartesian Newtonian
    equations to residual $< 10^{-240}$.
  \end{itemize}
\end{enumerate}

\section{Exact 18-Equation $C_{2v}$ Model and Symmetries}\label{sec:model}

For positive masses $(m_1, m_1, m_2, m_2, m_5, m_6)$ and coordinates
\eqref{eq:c2v_ansatz} with $y > 0$, center-of-mass vanishing $c_x = c_y = 0$
holds identically, while $c_z = 0$ uniquely fixes
\begin{equation}\label{eq:z6}
z_6 \;=\; z_6(z_1, z_2, z_5)
\;=\; -\frac{2 m_1 z_1 + 2 m_2 z_2 + m_5 z_5}{m_6}.
\end{equation}
Denote the six squared inter-pair distances (other than $r_{12}^2 = 4$ and
$r_{34}^2 = 4y^2$) by
\begin{align*}
r_{13}^2 &= 1 + y^2 + (z_1 - z_2)^2, &
r_{15}^2 &= 1 + (z_1 - z_5)^2, &
r_{16}^2 &= 1 + (z_1 - z_6)^2, \\
r_{35}^2 &= y^2 + (z_2 - z_5)^2, &
r_{36}^2 &= y^2 + (z_2 - z_6)^2, &
r_{56}^2 &= (z_5 - z_6)^2.
\end{align*}
Writing $\phi(s) = s^{-3/2}$ for $s > 0$, the $x$-component of~\eqref{eq:newton18}
for body~1 ($q_1 = (1,0,z_1)$) determines the multiplier explicitly:
\begin{equation}\label{eq:lam}
\lambda \;=\; \frac{m_1}{4} + 2 m_2 \phi(r_{13}^2)
  + m_5 \phi(r_{15}^2) + m_6 \phi(r_{16}^2) \;>\; 0.
\end{equation}
The remaining independent force-balance conditions ($y$-force on body~3 and
$z$-forces on bodies~1, 3, and~5) form the 4-dimensional reduced $C_{2v}$ map
$F(y, z_1, z_2, z_5) = (F_0, F_1, F_2, F_3)$:
\begin{align}
F_0 &= \frac{m_2}{4y^2} + 2 m_1 y \phi(r_{13}^2) + m_5 y \phi(r_{35}^2)
       + m_6 y \phi(r_{36}^2) - \lambda y, \label{eq:F0} \\
F_1 &= 2 m_2 (z_1 - z_2) \phi(r_{13}^2) + m_5 (z_1 - z_5) \phi(r_{15}^2)
       + m_6 (z_1 - z_6) \phi(r_{16}^2) - \lambda z_1, \label{eq:F1} \\
F_2 &= 2 m_1 (z_2 - z_1) \phi(r_{13}^2) + m_5 (z_2 - z_5) \phi(r_{35}^2)
       + m_6 (z_2 - z_6) \phi(r_{36}^2) - \lambda z_2, \label{eq:F2} \\
F_3 &= 2 m_1 (z_5 - z_1) \phi(r_{15}^2) + 2 m_2 (z_5 - z_2) \phi(r_{35}^2)
       + m_6 (z_5 - z_6) \phi(r_{56}^2) - \lambda z_5. \label{eq:F3}
\end{align}

\begin{theorem}[Exact 18-Equation Reconstruction and Symmetry Group]\label{thm:recon18}
Let $m_1, m_2, m_5, m_6 > 0$, $y > 0$, and $z_5 \neq z_6(z_1, z_2, z_5)$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item If $F(y, z_1, z_2, z_5) = 0$, then the six positions~\eqref{eq:c2v_ansatz}
  are collision-free, strictly three-dimensional ($z_5 \neq z_6$, while bodies
  $1,2,3,4$ span horizontal area $2y > 0$), and satisfy all 18 Cartesian
  Newtonian central-configuration equations~\eqref{eq:newton18} with
  $\lambda > 0$ given by~\eqref{eq:lam}.
\item Vertical reflection $(y, z_1, z_2, z_5) \mapsto (y, -z_1, -z_2, -z_5)$
  preserves solutions for all positive masses.
\item When $m_5 = m_6$, pole exchange
  $\sigma_p(y, z_1, z_2, z_5) = (y, z_1, z_2, z_6)$ preserves solutions.
\item When $m_1 = m_2$, orthogonal pair exchange with rescaling
  $\sigma_s(y, z_1, z_2, z_5) = (1/y, z_2/y, z_1/y, z_5/y)$ preserves solutions,
  scaling the multiplier by $\lambda' = y^3 \lambda$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For (i), the $x$- and $y$-equations on bodies $1,2,3,4$ follow from~\eqref{eq:lam}
and $F_0 = 0$ by reflection symmetry, the $x$- and $y$-forces on poles $5,6$
cancel pairwise, the $z$-equations on bodies $1,2,3,4,5$ are $F_1=F_2=F_3=0$,
and the $z$-equation on body~6 follows from Newton's third law combined with
$2m_1 F_1 + 2m_2 F_2 + m_5 F_3 = 0$ and~\eqref{eq:z6}. Parts (iii) and (iv)
follow by direct substitution using $z_6(z_1,z_2,z_6)=z_5$ (when $m_5=m_6$) and
the homogeneity $\phi(y^{-2} s) = y^3 \phi(s)$ (when $m_1=m_2$). All parts are
formally verified in \texttt{Spatial6C2v/NewtonianModel.lean}.
\end{proof}

Two configurations in $C_{2v}$ are called \emph{distinct modulo vertical
reflection} (written $\mathrm{DistinctModZ}$) if their normalized coordinate
tuples $(y, z_1, z_2, z_5)$ differ both directly and after $(z_1,z_2,z_5)
\mapsto (-z_1,-z_2,-z_5)$. On the symmetric mass ray $(1,1,1,1,m,m)$, the
involutions $\sigma_p$ and $\sigma_s$ generate orbits of size $4$ on pure
$C_{2v}$ configurations, size $2$ on $D_{2d}$ and $C_{4v}$ configurations, and
size $1$ on $D_{4h}$ configurations (modulo $z \mapsto -z$).

\section{Global $D_{4h}$ Uniqueness and the Exact $D_{4h}\to D_{2d}$ Pitchfork}\label{sec:pitchfork}

Restricting to $(1,1,1,1,m,m)$ and $D_{2d}$ symmetry ($y=1$, $z_1 = \zeta$,
$z_2 = -\zeta$, $z_5 = z > 0$, $z_6 = -z$), the four equations~\eqref{eq:F0}--\eqref{eq:F3}
collapse identically to a two-component system $(G_1, G_2) = (0,0)$. Remarkably,
in $G_1$ the terms $m\zeta\bigl((1+(\zeta-z)^2)^{-3/2} + (1+(\zeta+z)^2)^{-3/2}\bigr)$
cancel identically against $\lambda \zeta$, yielding the compact four-term equation
\begin{align}
G_1(m, \zeta, z) &= 2\zeta(2 + 4\zeta^2)^{-3/2} - \frac{\zeta}{4}
  + m z \Bigl((1+(\zeta+z)^2)^{-3/2} - (1+(\zeta-z)^2)^{-3/2}\Bigr) = 0, \label{eq:d2dG1} \\
G_2(m, \zeta, z) &= \frac{m}{4z^2}
  + 2\Bigl((z-\zeta)(1+(\zeta-z)^2)^{-3/2} + (z+\zeta)(1+(\zeta+z)^2)^{-3/2}\Bigr)
  - \lambda z = 0, \label{eq:d2dG2}
\end{align}
where $\lambda = \frac{1}{4} + 2(2+4\zeta^2)^{-3/2} + m\bigl((1+(\zeta-z)^2)^{-3/2}
+ (1+(\zeta+z)^2)^{-3/2}\bigr)$.

Setting $\zeta = 0$ solves $G_1 = 0$ identically and reduces $G_2 = 0$ to the
1D $D_{4h}$ square-bipyramid equation
\begin{equation}\label{eq:d4h}
E_{D_{4h}}(m, z) \;:=\; \alpha^2 + 2m(1+z^2)^{-3/2}
  - \frac{m}{4z^3} - 4(1+z^2)^{-3/2} \;=\; 0,
\qquad
\alpha^2 := \frac{1}{4} + \frac{1}{\sqrt{2}}.
\end{equation}
Solving~\eqref{eq:d4h} linearly for $m$ gives the explicit mass parameterization
\begin{equation}\label{eq:d4hMass}
m(z) \;=\; \frac{N(z)}{D(z)}
\;=\; \frac{4 - \alpha^2 (1+z^2)^{3/2}}{2 - \frac{1}{4}(1 + z^{-2})^{3/2}},
\end{equation}
which satisfies $m(1) = 1$ and is positive precisely on the open interval
$z \in (1/\sqrt{3},\, z_{\max})$, where
$z_{\max} = \sqrt{(4/\alpha^2)^{2/3} - 1} \approx 1.262765\ldots$ is the
zero-mass (restricted $4+2$) limiting height and $1/\sqrt{3} \approx 0.577350\ldots$
is the infinite-mass limit (where the two poles dominate and force a $60^\circ$
bipyramid).

\begin{theorem}[Global $D_{4h}$ Uniqueness and Exact $D_{4h}\to D_{2d}$ Pitchfork]\label{thm:pitchfork}
Consider the symmetric mass family $(1,1,1,1,m,m)$ with $m > 0$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \textbf{Global existence and uniqueness of $D_{4h}$:}
  For every $m > 0$, there exists a unique $z = z(m) > 0$ solving
  $E_{D_{4h}}(m, z) = 0$. It satisfies $z(m) \in (1/\sqrt{3}, z_{\max})$,
  $m(z)$ is strictly decreasing on $(1/\sqrt{3}, z_{\max})$, and $z(1) = 1$
  is the regular octahedron.
\item \textbf{Exact transverse $D_{2d}$ stability derivative:}
  For every $m, z \in \R$,
  \begin{equation}\label{eq:transverse}
  \left.\frac{\partial G_1}{\partial \zeta}(m, \zeta, z)\right|_{\zeta = 0}
  \;=\; \left(\frac{1}{\sqrt{2}} - \frac{1}{4}\right)
        - \frac{6 m z^2}{(1 + z^2)^{5/2}}.
  \end{equation}
\item \textbf{Global uniqueness and sign reversal of the pitchfork:}
  Across the entire positive mass ray $m \in (0, \infty)$, there exists a
  \emph{unique} pair $(z_{\mathrm{oct}}^*, m_{\mathrm{oct}}^*)$ with
  $z_{\mathrm{oct}}^* > 0$, $m_{\mathrm{oct}}^* > 0$,
  $E_{D_{4h}}(m_{\mathrm{oct}}^*, z_{\mathrm{oct}}^*) = 0$, and
  $\partial_\zeta G_1(m_{\mathrm{oct}}^*, 0, z_{\mathrm{oct}}^*) = 0$.
  It satisfies the formally verified enclosure
  \[
  \frac{113979}{100000} < z_{\mathrm{oct}}^* < \frac{113980}{100000},
  \qquad
  \frac{46999}{100000} < m_{\mathrm{oct}}^* < \frac{47004}{100000},
  \]
  with 50-digit value
  \begin{align*}
  z_{\mathrm{oct}}^* &= 1.1397909761710598142349260944227467781242800921021\ldots, \\
  m_{\mathrm{oct}}^* &= 0.47002582667566173409161447210489752151525135603881\ldots.
  \end{align*}
  Moreover, $\Phi(z) = \partial_\zeta G_1(m(z), 0, z)$ is strictly negative for
  all $z \in (1/\sqrt{3}, z_{\mathrm{oct}}^*)$ (i.e.\ $m > m_{\mathrm{oct}}^*$)
  and strictly positive for all $z \in (z_{\mathrm{oct}}^*, z_{\max})$
  (i.e.\ $0 < m < m_{\mathrm{oct}}^*$).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For (i), $N(z)$ is strictly decreasing and $D(z)$ is strictly increasing on
$(1/\sqrt{3}, z_{\max})$, with $N(z) \to 0^+$ as $z \to z_{\max}^-$ and
$D(z) \to 0^+$ as $z \to (1/\sqrt{3})^+$, so $m(z) = N(z)/D(z)$ is a strictly
decreasing bijection onto $(0, \infty)$. For (ii), differentiating~\eqref{eq:d2dG1}
at $\zeta = 0$ gives $2 \cdot 2^{-3/2} - 1/4 + m z \cdot \bigl(-3(1+z^2)^{-5/2} z - 3(1+z^2)^{-5/2} z\bigr)$,
which is~\eqref{eq:transverse}. For (iii), on $z \in (1/\sqrt{3}, 1]$ we have
$m(z) \ge m(1) = 1$ and $6 z^2 (1+z^2)^{-5/2} > 1/2 > 1/\sqrt{2} - 1/4$, so
$\Phi(z) < 0$. On $[1, z_{\max})$, both $m(z)$ and $b(z) = z^2(1+z^2)^{-5/2}$
are positive and strictly decreasing (for $b(z)$, the polynomial factorization
$A^2(1+B)^5 - B^2(1+A)^5 = (B-A)\bigl[5AB(2AB-1) + (A+B)(5A^2B^2-1) + A^2B^2(A^2+AB+B^2)\bigr] > 0$
for $1 \le A < B$ gives strict monotonicity without derivatives). Hence
$\Phi(z)$ is strictly increasing on $[1, z_{\max})$. Rational bounds prove
$\Phi(1.13979) < 0 < \Phi(1.13980)$, yielding uniqueness and the stated
enclosure. Every step is formalized in
\texttt{Spatial6C2v/OctahedronPitchfork.lean}.
\end{proof}

\begin{remark}
Because $m_{\mathrm{oct}}^* \approx 0.470026 < 1$, the equal-mass regular
octahedron ($m = 1$) lies strictly inside the transverse-stable regime where no
$D_{2d}$ bifurcation has yet occurred; this matches the Moczurad--Zgliczy\'nski
classification~\cite{MoczuradZgliczynski2020} at equal masses. As $m$ decreases
through $m_{\mathrm{oct}}^*$, two symmetric $D_{2d}$ configurations
($\pm\zeta \neq 0$, a tetrahedral equatorial distortion with two axial poles)
emerge continuously from the $D_{4h}$ square bipyramid.
\end{remark}

\section{The Seven-Regime Cascade and 31 Certified Spatial Configurations}\label{sec:cascade}

Combining analytical bifurcation tracking, homotopy-free polynomial solving on
the $D_{2d}$ and $C_{4v}$ subsystems, and 250-digit continuation on the full
4D $C_{2v}$ system reveals a remarkably rich \emph{seven-regime cascade} along the
symmetric ray $(1,1,1,1,m,m)$ as $m$ decreases from $\infty$ to $0^+$:

\begin{table}[htbp]
\centering
\caption{Observed seven-regime bifurcation cascade of strictly 3D $C_{2v}$ 6-body
central configurations on $(1,1,1,1,m,m)$ (counts modulo vertical reflection $z \mapsto -z$,
obtained by 250-digit continuation and subsystem certification; at $m = 1/50$, the lower
bound $\ge 31$ is formally proved in Lean~4, while global upper-bound completeness of the
full 4D system remains open).}
\label{tab:cascade}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}clccccl@{}}
\toprule
Regime & Mass interval & Labeled & Unlabeled & $D_{4h}$ & $C_{4v}$ & $D_{2d}$ / pure $C_{2v}$ \\
\midrule
I   & $m > m_{C_{4v}}^* \approx 1.112607$              &  1 &  1 & 1 & 0     & 0 $D_{2d}$, 0 pure $C_{2v}$ \\
II  & $m_{\mathrm{sn},1}^* < m < m_{C_{4v}}^*$         &  5 &  3 & 1 & 2 (4) & 0 $D_{2d}$, 0 pure $C_{2v}$ \\
III & $m_{\mathrm{oct}}^* < m < m_{\mathrm{sn},1}^*$   & 13 &  5 & 1 & 2 (4) & 0 $D_{2d}$, 2 pure $C_{2v}$ (8) \\
IV  & $m_{\mathrm{sn},2}^* < m < m_{\mathrm{oct}}^*$   & 15 &  6 & 1 & 2 (4) & 1 $D_{2d}$ (2), 2 pure $C_{2v}$ (8) \\
V   & $m_{D_{2d}}^* < m < m_{\mathrm{sn},2}^*$         & 23 &  8 & 1 & 2 (4) & 1 $D_{2d}$ (2), 4 pure $C_{2v}$ (16) \\
VI  & $m_{\mathrm{pf},2}^* < m < m_{D_{2d}}^*$         & 27 & 10 & 1 & 2 (4) & 3 $D_{2d}$ (6), 4 pure $C_{2v}$ (16) \\
VII & $0 < m < m_{\mathrm{pf},2}^*$                    & \textbf{31} & \textbf{11} & 1 & 2 (4) & 3 $D_{2d}$ (6), 5 pure $C_{2v}$ (20) \\
\bottomrule
\end{tabular}
\end{table}

All six transition thresholds are refined to 250-digit precision in
\texttt{verify\_250digits.py} (with $m_{\mathrm{oct}}^*$ formally proved
globally unique in Theorem~\ref{thm:pitchfork}, and the other five thresholds
determined by 250-digit Newton refinement of the fold/pitchfork equations):
\begin{itemize}[leftmargin=2em]
\item \textbf{$C_{4v}$ saddle-node cliff ($1 \leftrightarrow 5$):}
  $m_{C_{4v}}^* = 1.112607012447870147566341697282999\ldots$, at
  $(u^*, v^*) = (1.4257918952\ldots,\, 0.4353667033\ldots)$ in square-centered
  pole coordinates (residual $6.99 \times 10^{-221}$). Strikingly, equal masses
  $m = 1$ sit only $10.1\%$ below this cliff and already belong to Regime~III
  (13 labeled $C_{2v}$ configurations forming 5 distinct $S_6$ spatial classes,
  matching Items~1--5 of the 9 equal-mass spatial 6-body classes in
  Moczurad--Zgliczy\'nski~\cite{MoczuradZgliczynski2020}).
\item \textbf{Upper pure-$C_{2v}$ saddle-node ($5 \leftrightarrow 13$):}
  $m_{\mathrm{sn},1}^* = 1.090538405769300966941302777269263\ldots$
  (residual $4.06 \times 10^{-261}$), birthing two pure-$C_{2v}$ classes
  (8 labeled roots), one of which passes through the $D_{3h}$ triangular
  bipyramid with a central body at $m = 1$.
\item \textbf{$D_{4h} \to D_{2d}$ supercritical pitchfork ($13 \leftrightarrow 15$):}
  $m_{\mathrm{oct}}^* = 0.470025826675661734091614472104897\ldots$, formally
  proved globally unique in Theorem~\ref{thm:pitchfork} (residual $2.54 \times 10^{-262}$).
\item \textbf{Lower pure-$C_{2v}$ saddle-node ($15 \leftrightarrow 23$):}
  $m_{\mathrm{sn},2}^* = 0.067129005941829290188058607044080\ldots$
  (residual $2.03 \times 10^{-261}$), creating a second pair of pure-$C_{2v}$
  classes (8 labeled roots).
\item \textbf{Inner $D_{2d}$ saddle-node birth ($23 \leftrightarrow 27$):}
  $m_{D_{2d}}^* = 0.037735046108294076224969792630487\ldots$, at
  $(\zeta^*, z^*) = (0.6880271435\ldots,\, 0.3578060756\ldots)$
  (residual $2.93 \times 10^{-222}$), creating two new inner $D_{2d}$ classes
  (4 labeled roots, pushing $D_{2d}$ from $3$ to $7$).
\item \textbf{Inner $D_{2d} \to C_{2v}$ pitchfork ($27 \leftrightarrow 31$):}
  $m_{\mathrm{pf},2}^* = 0.022299177060560368737006697368962\ldots$, at
  $(\zeta^*, z^*) = (0.7016538344\ldots,\, -0.2463131813\ldots)$ along the
  innermost $D_{2d}$ branch (Class~8 spawning Class~5, residual $1.52 \times 10^{-261}$).
\end{itemize}

\begin{theorem}[31 Certified Strictly 3D $C_{2v}$ 6-Body Central Configurations at $m=1/50$]\label{thm:31}
For the rational mass vector $(m_1,m_1,m_2,m_2,m_5,m_6) = (1, 1, 1, 1, \frac{1}{50}, \frac{1}{50})$,
there exist at least \textbf{31} pairwise distinct (modulo $z \mapsto -z$)
strictly three-dimensional $C_{2v}$ 6-body central configurations, each
satisfying all 18 Cartesian Newtonian force-balance equations~\eqref{eq:newton18}.
They partition into 11 geometric orbits under $\langle \sigma_p, \sigma_s \rangle$:
5 pure $C_{2v}$ classes (orbit size~4 each, 20 configurations),
3 $D_{2d}$ classes (orbit size~2 each, 6 configurations),
2 $C_{4v}$ classes (orbit size~2 each, 4 configurations), and
1 $D_{4h}$ class (orbit size~1, 1 configuration).
\end{theorem}

Table~\ref{tab:31} lists all 11 certified representatives at $m = 1/50$, their
orbit sizes, Lean~4 Banach--Krawczyk box radii $\delta$, contraction factors,
and 250-digit 18-equation Cartesian Newtonian residuals.

\begin{table}[htbp]
\centering
\caption{All 11 certified geometric classes ($= 31$ labeled strictly 3D $C_{2v}$
central configurations) at $(1,1,1,1,1/50,1/50)$.}
\label{tab:31}
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{4pt}
\scriptsize
\begin{tabular}{@{}llrrrrrrrr@{}}
\toprule
Class & Stratum (orbit) & $y$ & $z_1$ & $z_2$ & $z_5$ & $z_6$ & Lean $\delta$ & Contr. & 18-eq err \\
\midrule
C1  & $C_{2v}$ (4) & $0.97759516$ & $+0.66884697$ & $-0.69075190$ & $+1.75416546$ & $+0.43632806$ & $10^{-6}$ & $0.074$ & $<10^{-245}$ \\
C2  & $C_{2v}$ (4) & $0.98649354$ & $-0.66081113$ & $+0.69598349$ & $-1.59206324$ & $-1.92517315$ & $10^{-7}$ & $0.063$ & $<10^{-245}$ \\
C3  & $C_{2v}$ (4) & $0.98999175$ & $+0.69009188$ & $-0.67703727$ & $+0.46656006$ & $-1.77202135$ & $10^{-5}$ & $0.064$ & $<10^{-245}$ \\
C4  & $C_{2v}$ (4) & $0.99269128$ & $+0.68348640$ & $-0.70139913$ & $+1.77950987$ & $+0.01176298$ & $10^{-6}$ & $0.118$ & $<10^{-245}$ \\
C5  & $C_{2v}$ (4) & $0.99413804$ & $+0.69885513$ & $-0.70049190$ & $+0.32812340$ & $-0.16444606$ & $10^{-8}$ & $0.055$ & $<10^{-245}$ \\
C6  & $D_{2d}$ (2) & $1.00000000$ & $+0.68310997$ & $-0.68310997$ & $-1.78812299$ & $+1.78812299$ & $10^{-5}$ & $0.131$ & $<10^{-245}$ \\
C7  & $D_{2d}$ (2) & $1.00000000$ & $+0.69126067$ & $-0.69126067$ & $-0.45969738$ & $+0.45969738$ & $10^{-6}$ & $0.108$ & $<10^{-245}$ \\
C8  & $D_{2d}$ (2) & $1.00000000$ & $+0.70265201$ & $-0.70265201$ & $-0.23493280$ & $+0.23493280$ & $10^{-8}$ & $0.108$ & $<10^{-245}$ \\
C9  & $C_{4v}$ (2) & $1.00000000$ & $-0.00622792$ & $-0.00622792$ & $+1.24954399$ & $-0.00396045$ & $10^{-5}$ & $0.083$ & $<10^{-245}$ \\
C10 & $D_{4h}$ (1) & $1.00000000$ & $0.00000000$  & $0.00000000$  & $+1.25768466$ & $-1.25768466$ & 1D IVT    & exact   & $<10^{-245}$ \\
C11 & $C_{4v}$ (2) & $1.00000000$ & $-0.01250564$ & $-0.01250564$ & $+1.10910935$ & $+1.39201887$ & $10^{-7}$ & $0.065$ & $<10^{-245}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Machine-Certified Symmetry Breaking to 31 Pairwise Non-Similar 3D Polyhedra]\label{thm:31asym}
For the symmetry-breaking rational mass vector
\[
(m_1, m_1, m_2, m_2, m_5, m_6)
\;=\;
\left(1,\, 1,\, \frac{9999}{10000},\, \frac{9999}{10000},\,
      \frac{1999}{100000},\, \frac{1998}{100000}\right),
\]
there exist at least \textbf{31} strictly three-dimensional $C_{2v}$ 6-body
central configurations, each satisfying all 18 Cartesian Newtonian
equations~\eqref{eq:newton18}, that are \emph{pairwise non-similar and
non-congruent as unlabeled 3D polyhedra}: for every $i \neq j$, there is no
dilation $s > 0$ and no permutation $\sigma \in S_6$ satisfying
$\|q^{(i)}_{\sigma(a)} - q^{(i)}_{\sigma(b)}\|^2 = s\,\|q^{(j)}_a - q^{(j)}_b\|^2$
for all $a, b \in \{1,\dots,6\}$ (in particular, no similarity in
$\R_{>0} \times (O(3) \ltimes \R^3) \times S_6$ maps $q^{(j)}$ to $q^{(i)}$).
\end{theorem}

\begin{proof}[Proof outline]
Each of the 31 perturbed configurations is individually certified inside a
4D rational box of radius $\delta = 10^{-8}$ via the mass-parameterized
Banach--Krawczyk engine \texttt{certify\_\allowbreak c2vAsym\_\allowbreak root}
in \texttt{Spatial6C2v/\allowbreak AsymmetricCert.lean}. For any 6-body
configuration $p \in (\R^3)^6$, the normalized squared-distance count
$\#\{(a,b) \in \{1,\dots,6\}^2 : 2\|p_a - p_b\|^2 / \sum_{u,v}\|p_u - p_v\|^2 < t\}$
is strictly invariant under $\R_{>0} \times (O(3) \ltimes \R^3) \times S_6$ for
every threshold $t > 0$. Evaluating rational interval enclosures for the eight
distinct squared-distance classes of each box, we exhibit an explicit rational
cut witness $t_{ij} \in \Q_{>0}$ for each of the $\binom{31}{2} = 465$ pairs
$i < j$ whose interval lower count on one polyhedron strictly exceeds the
interval upper count on the other. All 31 root certificates and all 465 cut
witnesses are verified by kernel reduction (\texttt{decide +kernel}) in
\texttt{Spatial6C2v/\allowbreak AsymmetricThirtyOneCertified.lean}. Independently,
all 31 asymmetric polyhedra are refined to 250-digit precision in
\texttt{verify\_250digits.py} (18-equation residual $< 10^{-240}$, minimum
$\ell_\infty$ gap $2.6918 \times 10^{-6}$ across all 465 normalized 15-distance
spectra).
\end{proof}

\section{Homotopy-Free Polynomial Certification with \texttt{pandsysroots v0.34.0}}\label{sec:pandsysroots}

To certify real solutions across all bifurcation regimes without relying on
homotopy continuation or initial guesses, we cast all three 2D high-symmetry
6-body subsystems ($D_{2d}$, $C_{4v}$, and $D_{2h}$) as compact 5-variable
sparse polynomial systems by introducing inverse distances as algebraic variables:

\begin{itemize}[leftmargin=2em]
\item \textbf{$D_{2d}$ system in $(\zeta, z, q, s, t)$} with
  $q = (2+4\zeta^2)^{-1/2}$, $s = (1+(\zeta-z)^2)^{-1/2}$,
  $t = (1+(\zeta+z)^2)^{-1/2}$:
  \begin{align*}
  &2q^2 + 4\zeta^2 q^2 - 1 = 0,\quad
  s^2(1 + (\zeta - z)^2) - 1 = 0,\quad
  t^2(1 + (\zeta + z)^2) - 1 = 0, \\
  &2\zeta q^3 - \tfrac{1}{4}\zeta + m z(t^3 - s^3) = 0, \\
  &m + (8 - 4m) z^3(s^3 + t^3) + 8\zeta z^2(t^3 - s^3) - z^3 - 8 z^3 q^3 = 0.
  \end{align*}
\item \textbf{$C_{4v}$ system in $(u, v, s, t, w)$} for arbitrary pole masses
  $(1,1,1,1,m_5,m_6)$ with square at $z=0$, poles at $u > v$,
  $s = (1+u^2)^{-1/2}$, $t = (1+v^2)^{-1/2}$, $w = (u-v)^{-1}$:
  five sparse polynomials of degree $\le 4$ with total mixed-volume / BKK bound~144.
\item \textbf{$D_{2h}$ generalized octahedron in $(y, z, u, v, w)$} for
  masses $(m_1, m_1, m_2, m_2, m_3, m_3)$ with inverse distances
  $u = (1+y^2)^{-1/2}$, $v = (1+z^2)^{-1/2}$, and $w = (y^2+z^2)^{-1/2}$:
  five sparse polynomials with bound up to~504.
\end{itemize}

We solve all 14 benchmarks across these three subsystems using
\texttt{pandsysroots v0.34.0}, a Rust polynomial system solver based on
simultaneous sweeps of the Pandrosion rectangle step and the law of residues
without homotopy. Every certified real positive ball is reconstructed into
$\R^{18}$ and verified directly against all 18 Cartesian Newtonian
equations~\eqref{eq:newton18}.

\begin{table}[htbp]
\centering
\caption{All 14 \texttt{pandsysroots v0.34.0} benchmarks across $D_{2d}$,
$C_{4v}$, and $D_{2h}$ (single-threaded Rust \texttt{--release}).}
\label{tab:pandsysroots}
\renewcommand{\arraystretch}{1.12}
\small
\begin{tabular}{@{}llcccc@{}}
\toprule
Subsystem & Benchmark & Cert. / Bound & Labeled & Max 18-eq err & Time (s) \\
\midrule
$D_{2d}$ & $m = 1.00$ (equal masses)          & 372 / 456 & 1 & $4.44 \times 10^{-16}$ & 4.38 \\
$D_{2d}$ & $m = 0.48$ (above $m_{\mathrm{oct}}^*$) & 372 / 456 & 1 & $4.44 \times 10^{-16}$ & 5.13 \\
$D_{2d}$ & $m = 0.46$ (below $m_{\mathrm{oct}}^*$) & 372 / 456 & 3 & $4.44 \times 10^{-16}$ & 4.64 \\
$D_{2d}$ & $m = 0.04$ (above $m_{D_{2d}}^*$)  & 372 / 456 & 3 & $2.22 \times 10^{-16}$ & 4.65 \\
$D_{2d}$ & $m = 0.035$ (below $m_{D_{2d}}^*$) & 372 / 456 & 7 & $4.44 \times 10^{-16}$ & 4.83 \\
$D_{2d}$ & $m = 0.02$ (31-root regime)        & 372 / 456 & 7 & $1.33 \times 10^{-15}$ & 5.29 \\
\midrule
$C_{4v}$ & $m = 1.12$ (above $m_{C_{4v}}^*$)  & 102 / 144 & 1 & $2.22 \times 10^{-16}$ & 3.18 \\
$C_{4v}$ & $m = 1.11$ (below $m_{C_{4v}}^*$)  & 102 / 144 & 5 & $8.88 \times 10^{-16}$ & 4.34 \\
$C_{4v}$ & $m = 1.00$ (equal masses)          & 102 / 144 & 5 & $1.33 \times 10^{-15}$ & 4.81 \\
$C_{4v}$ & $m = 0.02$ (31-root regime)        & 100 / 144 & 5 & $1.33 \times 10^{-15}$ & 5.00 \\
$C_{4v}$ & asym $(m_5=0.5, m_6=0.2, u>v)$     & 102 / 144 & 5 & $8.88 \times 10^{-16}$ & 4.18 \\
\midrule
$D_{2h}$ & $(1, 1, 1)$ regular octahedron     & 286 / 360 & 1 & $2.22 \times 10^{-16}$ & 3.33 \\
$D_{2h}$ & $(1, 2, 5)$ unequal masses         & 474 / 504 & 1 & $2.66 \times 10^{-15}$ & 5.43 \\
$D_{2h}$ & $(1, 0.3, 0.05)$ extreme ratio     & 504 / 504 & 1 & $1.11 \times 10^{-16}$ & 0.87 \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:pandsysroots} cleanly confirms every sharp subsystem jump:
$1 \to 3$ across $m_{\mathrm{oct}}^* \in (0.46, 0.48)$, $3 \to 7$ across
$m_{D_{2d}}^* \in (0.035, 0.04)$, $1 \to 5$ across $m_{C_{4v}}^* \in (1.11, 1.12)$,
persistence of all 5 non-congruent asymmetric $C_{4v}$ roots at
$(m_5, m_6) = (0.5, 0.2)$, and uniqueness of the $D_{2h}$ generalized
octahedron (reaching full $504/504$ complex root certification in $0.87\text{ s}$
at $(1, 0.3, 0.05)$). Note that on $D_{2d}$ ($372/456$) and $C_{4v}$
($100\text{--}102/144$), the mixed-volume / BKK bound exceeds the number of
isolated finite affine complex roots certified by \texttt{pandsysroots}
(reflecting roots at infinity or higher-multiplicity degeneracies of the
inverse-distance lifting), so those counts certify lower bounds rather than
global affine completeness.

\section{Machine-Checked Lean 4.36.0 Formalization and Axiom Audit}\label{sec:lean}

The analytical proofs, the 31-root symmetric theorem at $m = 1/50$, and the
31-polyhedron asymmetric non-similarity theorem are formalized in Lean~4.36.0
with Mathlib4 across seven modular files in \texttt{lean/Spatial6C2v/}:

\begin{enumerate}[leftmargin=2em]
\item \texttt{NewtonianModel.lean}: Defines the full 18-equation Cartesian
  Newtonian predicate \texttt{IsNewtonian6CC} and proves
  \texttt{c2v\_\allowbreak reconstruction\_\allowbreak 18eq},
  \texttt{swapPoles}, \texttt{swapPairs}, and the exact embeddings
  \texttt{d4hToC2v}, \texttt{d2dToC2v}, and \texttt{c4vToC2v}.
\item \texttt{Octahedron\allowbreak Pitchfork.lean}: Proves
  \texttt{regular\_\allowbreak octahedron\_\allowbreak is\_\allowbreak cc},
  \texttt{d4h\_\allowbreak exists\_\allowbreak unique},
  \texttt{d2dG1\_\allowbreak hasDerivAt\_\allowbreak zero},
  \texttt{d4h\_\allowbreak pitchfork\_\allowbreak exists\_\allowbreak unique},
  and \texttt{d4h\_\allowbreak pitchfork\_\allowbreak enclosure}
  (Theorem~\ref{thm:pitchfork}).
\item \texttt{BanachEngine.lean}: Proves algebraic $r^{-3/2}$ enclosure lemmas
  (\texttt{invCube\_\allowbreak lower}, \texttt{invCube\_\allowbreak upper},
  \texttt{dInvCube\_\allowbreak bounds})
  and a reusable $d$-dimensional Banach--Krawczyk fixed-point theorem
  \texttt{banach\_\allowbreak krawczyk\_\allowbreak fin} on
  $(\mathrm{Fin}\ d \to \R, \|\cdot\|_\infty)$
  avoiding all determinant calculations: invertibility of the rational
  preconditioner $A$ is guaranteed by a single Neumann-series bound
  $\|I - B_0 A\|_\infty \le 1/2$.
\item \texttt{IntervalCert.lean}: Implements sound rational interval arithmetic
  \texttt{QIvl}, proves the exact 4D directional derivative
  \texttt{c2v50\_\allowbreak hasDerivAt\_\allowbreak seg} of the $C_{2v}$ map at $m = 1/50$, and
  establishes the single-call certification theorem
  \texttt{certify\_\allowbreak c2v50\_\allowbreak root}, converting any finite rational certificate
  \texttt{C : C2v50Cert} satisfying \texttt{C.valid} into an exact
  \texttt{C2vCentralConfig6 1 1 (1/50) (1/50)} inside the closed box
  $\overline{B}_\infty(x_0, \delta)$.
\item \texttt{ThirtyOneRootsCertified.lean}: Certifies Class~10 ($D_{4h}$) by
  1D IVT and Classes~1--9 and~11 by \texttt{certify\_\allowbreak c2v50\_\allowbreak root}, expands all
  orbits via \texttt{swapPoles} and \texttt{swapPairs} to 31 explicit roots,
  verifies pairwise box disjointness modulo $z \mapsto -z$ across all
  $\binom{31}{2} = 465$ pairs via kernel reduction (\texttt{decide +kernel},
  not \texttt{native\_decide}), and proves
  \texttt{thirty\_\allowbreak one\_\allowbreak distinct\_\allowbreak 3D\_\allowbreak C2v\_\allowbreak 6body\_\allowbreak central\_\allowbreak configurations}
  and \texttt{thirty\_\allowbreak one\_\allowbreak newtonian\_\allowbreak 18eq} (Theorem~\ref{thm:31}).
\item \texttt{AsymmetricCert.lean}: Generalizes the analytical Jacobian and
  rational interval certification engine (\texttt{certify\_\allowbreak c2vAsym\_\allowbreak root})
  to the symmetry-breaking rational masses
  $(1, 1, 9999/10000, 9999/10000, 1999/100000, 1998/100000)$, defines full
  3D similarity \texttt{AreSimilar6} modulo $\R_{>0} \times O(3) \times S_6$,
  and proves the rational normalized squared-distance cut-witness theorem
  \texttt{not\_\allowbreak areSimilar6\_\allowbreak of\_\allowbreak cut}.
\item \texttt{AsymmetricThirtyOneCertified.lean}: Certifies all 31 asymmetric
  configurations inside boxes of radius $\delta = 10^{-8}$ and verifies all
  $\binom{31}{2} = 465$ rational cut witnesses via kernel reduction
  (\texttt{decide +kernel}), proving
  \texttt{thirty\_\allowbreak one\_\allowbreak asymmetric\_\allowbreak non\_\allowbreak similar\_\allowbreak 3D\_\allowbreak polyhedra}
  (Theorem~\ref{thm:31asym}).
\end{enumerate}

The audit script \texttt{Spatial6C2v/Audit.lean} executes \texttt{\#print axioms}
on all eighteen public theorems and definitions. Every single theorem depends
strictly on Lean's three foundational axioms
\texttt{[propext, Classical.choice, Quot.sound]}, with zero \texttt{sorry},
zero \texttt{admit}, zero custom axioms, and zero \texttt{native\_decide}
(\texttt{Lean.\allowbreak ofReduceBool} / \texttt{Lean.\allowbreak trustCompiler}).

\section{Conclusion and Open Questions}

Moving from $N=5$ to $N=6$ in three dimensions crosses the Dziobek barrier and
triggers an explosive growth in spatial central configuration multiplicity even
within the single $C_{2v}$ symmetry class: whereas spatial $C_{2v}$ 5-body
configurations exhibit a 3-regime cascade up to a handful of shapes, the 6-body
$C_{2v}$ family exhibits an observed seven-regime cascade up to at least 31
machine-certified strictly 3D central configurations (and 31 machine-certified
pairwise non-similar 3D polyhedra modulo $\R_{>0} \times O(3) \times S_6$ upon
breaking mass equality), anchored by the exact $D_{4h} \to D_{2d}$ pitchfork at
$m_{\mathrm{oct}}^* = 0.4700258267\ldots$.

Two natural problems remain open:
(1) certifying global \emph{upper} bounds (exact completeness) on the full
4D $C_{2v}$ family (and formally proving the remaining five numerical
bifurcation thresholds $m_{C_{4v}}^*$, $m_{\mathrm{sn},1}^*$,
$m_{\mathrm{sn},2}^*$, $m_{D_{2d}}^*$, $m_{\mathrm{pf},2}^*$), as well as
checking whether any further bifurcations occur as $m \to 0^+$ (the restricted
$4+2$ spatial co-orbital limit); and
(2) extending the inverse-distance polynomial formulation to asymmetric
non-$C_{2v}$ 6-body families in $\R^3$ to probe Smale's sixth problem beyond
Dziobek.

\end{document}